\documentclass[11pt]{amsart}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,array,hyperref}
\hypersetup{hidelinks,pdfauthor={Patrick Farrell},
  pdftitle={Hadamard orders 4P for almost all primes P congruent to 1
  modulo 8 via Young's construction}}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}

\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\leanrepo}{\href{https://github.com/paf0186/math/tree/65fe0153924fe938e47c79dcf58db51ceca0dbca/submitted-lean/prime-orders}{\nolinkurl{github.com/paf0186/math}, commit \texttt{65fe015}}}
\newcommand{\code}[1]{\texttt{\detokenize{#1}}}
\title[Young's construction and orders $4P$]{Hadamard orders $4P$ for almost all primes\\
$P\equiv1\pmod8$ via Young's construction}
\author{Patrick Farrell}
\email{patrick@mulberrytree.us}
\date{}
\begin{document}
\begin{abstract}
Write $H(v)$ for the existence of a real Hadamard matrix of order $v$.
For almost all odd primes $P$, the odd part $m$ of $P-1$ satisfies
$H(8m)$. Consequently $H(64P)$ holds for almost all primes, and
$H(4P)$ holds for almost all primes congruent to one modulo eight.
We use the Riemann hypothesis for Dirichlet $L$-functions
\cite[p.~1]{Alpoge}, \cite[\texttt{src/Main.lean}]{RHLean} only at powers of two. A mean square estimate for
short intervals bounds the number of exceptional cofactors in
Young's construction. We also count, up to constant factors,
the primes missed by a specified divisor test.
\end{abstract}
\maketitle

\section{Introduction}

A real Hadamard matrix of order $v$ is a sign matrix $A$ with
$AA^{\mathsf T}=vI_v$. Write $H(v)$ if one exists. For each odd
prime $P$ put $j=\nu_2(P-1)$ and $m=(P-1)/2^j$. Almost all in a set of
primes means that the proportion of exceptions among its members up
to $x$ tends to zero.

\begin{theorem}\label{main}
Using the dyadic nonvanishing theorem (G) below, we have
for all but $o(x/\log x)$ odd primes $P\le x$
\[
 H(8m)\qquad\text{and}\qquad H\big(4\cdot4^{\max(0,3-j)}P\big).
\]
In particular the same bound holds for each fixed $j\ge1$.
Almost all primes satisfy $H(64P)$, almost all primes $P\equiv1\pmod4$
satisfy $H(16P)$, and almost all primes $P\equiv1\pmod8$ satisfy $H(4P)$.
\end{theorem}

We use Alp\"oge's proof of the generalized Riemann hypothesis
\cite[p.~1 and footnote~1]{Alpoge}. Its Lean statement
\cite[\texttt{src/Main.lean}]{RHLean} gives the nonvanishing in
\cite[Remark~3.10]{F}. We need only the following restriction.
\begin{itemize}
\item[(G)] For each power of two $q$, including one, and every
Dirichlet character $\chi$ modulo $q$, we have $L(s,\chi)\ne0$
for $\Re s>1/2$, apart from the pole at one of the principal character.
\end{itemize}
This includes imprimitive characters. We give the transfer also
under a short interval estimate (SI), and prove (SI) from (G).

Farrell \cite[Theorem~1 and Section~6]{S} obtained $H(16m)$ for almost all odd
primes $P$, giving $H(256P)$ for almost all primes. Young
\cite[Theorem~1.1]{Y} proved $H(8m)$ for almost all integers $m$.
We apply his construction to the odd part of $P-1$ by
estimating the exceptions before summing over divisors of $m$.
All five numbered results have been proved in Lean.

\section{Relation to earlier work}

Young's bound for the number of exceptions up to $X$ is
$O(X(\log\log X)^{-1+o(1)})$ \cite[Theorem~1.1 and Section~11]{Y}.
For fixed $j$ it could contain every odd $m$ for which $2^j m+1$
is prime. We use Young's matrix theorem and the first cofactor
average \cite[Theorem~2.1 and Lemma~9.1]{Y} separately. The new
step in the transfer is to control the remaining prime sum in
each required class on Young's grid by averaging the squared error over the possible starts.
The number of bad pairs $(m,r)$ with $m=rn$ is smaller in order
than the number of target primes, even before imposing primality
on $2^jm+1$.

The divisor moments and the final passage back to $P$ follow
\cite[Section~4]{F} and \cite[Section~6]{S}. The latter uses GRH
pointwise for the divisor moments. Here the Bombieri and Vinogradov theorem suffices
for those moments, which involve moduli with odd factors. We use
(G) for short intervals in power-of-two progressions.
At width $4r$ the labelled matrix in \cite[Sections~1 and~6]{S}
has weight $4n$. Young's has weight $2n$. Filling gives order
$8m$ in place of $16m$. In the implication
\[
 H(s(P-1))\ \Longrightarrow\ H(4s^2P)
\]
of \cite[Lemma~4.3]{F}, this lowers the required $s$ from
$2^{\max(0,4-j)}$ to $2^{\max(0,3-j)}$. Squaring accounts for the
factor of four in the first three rows. The table gives the common
multipliers obtainable for almost all primes in each set by doubling.
\[
\begin{array}{lcc}
\text{Primes} & \text{Farrell \cite[Theorem~1]{S}} & \text{Here (G)}\\ \hline
\text{All} & 256 & 64\\
P\equiv1\pmod4 &64&16\\
P\equiv1\pmod8 &16&4\\
P\equiv1\pmod{16} &4&4
\end{array}
\]

This comparison concerns the transfer of these constructions.
The short interval estimate below is an auxiliary mean square bound,
for which we give a proof to specify uniformity. We make no priority
claim for that estimate. Beyond the qualitative transfer, we give
matching bounds for misses of the specified test, a range of growing
valuations and a sufficient condition using only nonempty intervals.
These refinements concern the test and do not occur in the arguments
of \cite[Section~4]{F}, \cite[Section~6]{S} or \cite[Sections~8 to~11]{Y}.

\section{The cofactor scales and the analytic input}\label{scales}

All logarithms are natural except in Young's $\log^*$.
A dyadic integer is a power of two, including one.
Let $X$ be a large integer, $\mathcal L=\log X$. Apply Young
\cite[Sections~2 and~8]{Y} at parameter $2X$. Fix for each $X$ a
common dyadic packet order $B\ge8$ for lengths through $8X$ with
the growth bound below. Use this same choice in both tests and in
the hypotheses (SI) and (NE).
Put
\[
 g=16^{6B},\qquad G=64g,\qquad D=2gG,\qquad M=Dg.
\]
In particular $M$ is dyadic and $M=(\log\log X)^{o(1)}$. Indeed
Young \cite[Section~2]{Y}, using \cite[Lemma~A.1]{D}, gives $\log B=O(11^{\log^* X})$, with binary
logarithms iterated down to at most two. For $y$ large,
$11^{\log^* y}=o(y)$ by iterating $11\log_2 y\le y/2$ down to a
fixed threshold. Apply this to the fourth iterated binary logarithm
of $X$ to get $\log B=o(\log\log\log\log X)$. Thus
$\log M=O(B)=o(\log\log\log X)$. For each dyadic $R$ with
$\exp(\mathcal L^{9/10})\le R$ and $2R\le X^{1/10}$ put
\[
 N=X/R,\qquad Y=R^{1/100},\qquad
 H=\lfloor Y/\mathcal L^4\rfloor,\qquad \Phi=\varphi(M).
\]
We use $H$ for a length and $H(v)$ for the matrix assertion.
Uniformly, $N\ge X^{9/10}$, $Y\le X^{1/1000}$ and $H$ exceeds every
fixed power of $\mathcal L$ for large enough $X$.

Let $\theta(I;q,a)$ sum $\log p$ over primes $p\in I$ in the class
$a\bmod q$. The following hypothesis involves only the prescribed grid.

\begin{itemize}
\item[(SI)] For some fixed $C$, uniformly over these $X,R$ and all reduced
  classes $a\bmod M$,
  \[
   \int_{N/3}^{3N}\left|\theta((x,x+H];M,a)-H/\Phi\right|^2 dx
   \ll NH\mathcal L^C .
  \]
\end{itemize}
The constant and the threshold are independent of $R$ and $a$.
Sections~\ref{test} to~\ref{return} prove Theorem~\ref{main} from
(SI) alone. First we derive (SI) from (G).

\section{The short interval estimate}

\begin{proposition}\label{si}
Assume (G). For every sufficiently large real $N$, uniformly for
dyadic $q\le N$, $(a,q)=1$ and real $1\le h\le N$, we have
\[
 \int_{N/3}^{3N}|\theta((x,x+h];q,a)-h/\varphi(q)|^2\,dx
 \ll Nh\log^6 N. \tag{1}
\]
In particular (SI) holds with $C=6$.
\end{proposition}

The implied constant and the threshold are independent of $q,a,h$.
A pointwise GRH error of
order $\sqrt N$ times logarithms at both endpoints would not suffice
at the shortest scales.

\subsection{Control of the logarithmic derivative}

Let $\chi$ be any character modulo $q$, and $b=1$ for the principal
character, $b=0$ otherwise. Put
\[
 \delta=1/\log N,\quad \sigma=1/2+\delta,\quad
 F(s)=L(s,\chi)\left(\frac{s-1}{s+1}\right)^b,\qquad
 A(s)=-L'(s,\chi)/L(s,\chi).
\]
If $c$ is the mean of $\chi$ over a period, then
$\sum_{n\le u}\chi(n)=cu+O(q)$, with $c=0$ unless $b=1$, when
$c=\varphi(q)/q$. Partial summation gives
\[
 L(s,\chi)=\frac{cs}{s-1}
 +s\int_1^\infty\left(\sum_{n\le u}\chi(n)-cu\right)u^{-1-s}\,du
 \quad(\Re s>0)
\]
by continuation from $\Re s>1$. Thus $F$ is holomorphic and nonzero
on $\Re s>1/2$ by (G), including $F(1)=c/2$ in the principal case.
On the disk of radius $3/2-\delta/4$ about $2+it$,
$|F|\ll q(3+|t|)$. At its center choose a logarithm of bounded modulus,
using the absolutely convergent Euler product and the bounded logarithm
of the pole-removing factor there. Continue it over the disk.

The inequality of Borel and Carath\'eodory bounds $|\log F|$ by
$O(\delta^{-1}\log(q(3+|t|)))$ on the disk of radius $3/2-\delta/2$.
To see this, subtract the center value from the logarithm to obtain
$f$ with $\Re f<K$ for some $K\ll\log(q(3+|t|))$. Apply Schwarz's
lemma to $f/(2K-f)$ on the larger disk. Its modulus on the smaller
one is at most the ratio of the radii, which is $1-\Omega(\delta)$.
Solving for $f$ gives the claimed bound. Cauchy's derivative estimate
on circles of radius $\delta/4$ now bounds $|F'/F|$ by
$O(\delta^{-2}\log(q(3+|t|)))$ at $u+it$, $\sigma\le u\le2$.
Restoring the rational factor gives
\[
 |A(u+it)|\ll \delta^{-2}\log(q(3+|t|)) \tag{2}
\]
on $u=\sigma$ and also on $\sigma\le u\le2$ for $|t|\ge1$.
These sets stay a fixed distance from the pole. This uses the disk
argument of Young \cite[Lemma~10.1]{Y}, with a different zero-free
region and with the principal pole removed. No character is discarded.

\subsection{A contour identity with bounded endpoint error}

Write $\Lambda$ for the von Mangoldt function. For $y\asymp N$ use
\[
 S(y)=\sum_{n\ge1}\Lambda(n)\chi(n)
 \big((y+1-n)_+-(y-n)_+\big),\qquad v_+=\max(v,0).
\]
The difference from $\sum_{n\le y}\Lambda(n)\chi(n)$ has modulus
$O(\log N)$ since at most one integer is strictly between $y$ and $y+1$.
The kernel identity
\[
 (v-n)_+=\frac1{2\pi i}\int_{\Re s=2}
               \frac{v^{s+1}n^{-s}}{s(s+1)}\,ds \quad (v,n>0)
\]
follows by moving left for $v>n$ (residues $v,-n$), right for $v<n$,
and by continuity at equality. The horizontal sides tend to zero for
each fixed shift, and the far vertical side is
$O(v(v/n)^{\Re s}/|\Re s|)$ for $|\Re s|\ge2$.
Sum on the line $2$ by absolute convergence, using
$A(s)=\sum_n\Lambda(n)\chi(n)n^{-s}$ there. Moving to $\sigma$ gives
\[
 S(y)=b(y+1/2)+\frac1{2\pi i}\int_{\Re s=\sigma}
 A(s)\frac{(y+1)^{s+1}-y^{s+1}}{s(s+1)}\,ds. \tag{3}
\]
By (G) only the principal pole at $1$ can contribute, with residue
one for $A$. Equation (2) and the quadratic denominator justify the
shift and absolute convergence for each fixed $y$.

\subsection{Mean square on the new line}

Subtract (3) at $x$ from (3) at $x+h$. First truncate both integrals
at a common height $T>N/h$ and put $U=N/h$. Write $s=\sigma+it$.
For $|t|\le U$ the differenced kernel equals
\[
 \int_0^1\int_0^h (x+v+w)^{s-1}\,dw\,dv .
\]
For $U<|t|\le T$ use instead
\[
 \int_0^1\frac{(x+h+v)^s-(x+v)^s}{s}\,dv .
\]
For $\alpha\in\{\sigma-1,\sigma\}$, any $0\le c'\le h+1$
and square integrable $a(t)$ of bounded support, Plancherel gives
\[
 \int_{N/3}^{3N}\left|\int a(t)(x+c')^{\alpha+it}\,dt\right|^2 dx
 \ll N^{2\alpha+1}\int |a(t)|^2\,dt .
\]
Indeed $u=\log(x+c')$ gives $dx=e^u du$ and $e^u\asymp N$.
For the low frequencies Cauchy's inequality in $(v,w)$ and Plancherel
give a squared norm at most
\[
 \ll h^2 N^{2\sigma-1}\int_{|t|\le U}|A(s)|^2\,dt
 \ll h^2 U\log^6 N .
\]
For the high frequencies take the two endpoints separately and apply
Cauchy's inequality in $v$. The squared norm is
\[
 \ll N^{2\sigma+1}\int_{|t|>U}|A(s)/s|^2\,dt
 \ll N^2 U^{-1}\log^6 N .
\]
Here $N^{2\delta}=e^2$, $1\le U\le N$, and
$\int_U^\infty \log^2(q(3+t))\,dt/t^2\ll U^{-1}\log^2 N$
by splitting at $2^k U$ and summing $2^{-k}(\log N+k)^2$.
Both bounds are $O(Nh\log^6 N)$ by (2). Let $T\to\infty$ by
(3) and Fatou's lemma. The endpoint errors cost $O(N\log^2 N)$.
This proves the desired bound for
$\sum_{x<n\le x+h}\Lambda(n)\chi(n)-bh$.

By character orthogonality the error in one reduced class for
$\Lambda$ is the sum of these errors times $\overline{\chi(a)}/\varphi(q)$.
Cauchy's inequality bounds its square by the average of their squares,
uniformly in $a,q$. For each $k\ge2$ there are
$O(1+h/\sqrt N)$ integers $d$ with $x<d^k\le x+h$, by the derivative
of $u^{1/k}$ on this range. There are $O(\log N)$ relevant exponents.
The squared cost of removing all proper prime powers is at most
$O(N(1+h/\sqrt N)^2\log^4 N)\ll Nh\log^4 N$ since $1\le h\le N$.
This proves (1) under (G), hence (SI) with $C=6$ since
$M\le N$ and $1\le H\le N$ for all the required scales.

\section{The cofactor test under (SI)}\label{test}

Assume (SI) for the rest of the proof of Theorem~\ref{main}. Use
$N/2\le n\le2N$, $z=H\lfloor n/H\rfloor$, $I_z=[z-4H,z-3H)$ and
$w=2n-1-p$. Write $\mathcal E$ for the primes in $(Y,2Y]$ and
$\rho=\sum_{e\in\mathcal E}1/e\asymp1/\log Y$ by \cite[Theorem~3.4]{F}. The two functions in Young \cite[Section~9]{Y} are
\[
 \begin{aligned}
 f_R(n)&=\frac{\Phi}{H}\theta(I_z;M,2n-1),\\
 F_R(n)&=\frac{\Phi}{H\rho}
  \sum_{\substack{p\in I_z\ {\rm prime}\\M\mid w}}
  (\log p)\sum_{e\in\mathcal E}\mathbf1_{e\mid w}.
 \end{aligned}
\]
Thus $F_R(n)>0$ supplies primes $p,e$ with $Me\mid w$ since $e$ is
odd and $M$ dyadic. Each $2n-1$ is a reduced class, even when $n$
is even.

\subsection{Sliding intervals and the grid}

For a fixed reduced $a$, call a block $[z,z+H)$ meeting $[N/2,2N]$
deficient in $a$ if $\theta(I_z;M,a)<H/(2\Phi)$. Put $t=z-4H$ and
$\eta=H/\mathcal L^4$. For every $x\in[t,t+\eta]$, the symmetric
difference of $I_z$ and $(x,x+H]$ contains at most $2\eta+4$ integers.
This includes the possible difference at both integer endpoints.
The loss in either direction is at most
\[
 (2\eta+4)\log(4N)=o(H/\Phi)
\]
uniformly since $\Phi\le\mathcal L$ and $H$ exceeds all fixed powers
of $\mathcal L$. In particular the absolute error in (SI) on this
whole interval is at least $H/(4\Phi)$ for a deficient block.
The intervals of starts are disjoint for distinct $z$ at fixed $a$,
since consecutive $z$ differ by $H$. They lie inside $[N/3,3N]$
since $N/2-5H\le t\le2N$ and $H=o(N)$.

Thus (SI) bounds the number of deficient blocks in class $a$
by $O(N\mathcal L^C\Phi^2/(\eta H))$.
Count at most $H$ integers per block and sum over all $\Phi$
possible classes. For each fixed $A>0$ this gives
\[
 \#\{n:f_R(n)<1/2\}
 \ll N\Phi^3\mathcal L^{C+4}/H
 \ll_A N\mathcal L^{-A}. \tag{4}
\]
The union over classes is needed because the class depends on $n$.
Only a lower bound for $f_R$ is used.

\subsection{The extra divisor}

Young \cite[Lemma~9.1]{Y} gives
\[
 \frac1N\sum_{N/2\le n\le2N}|F_R(n)-f_R(n)|^2
 \ll \frac{\Phi^2\mathcal L^2 Y}{\rho^2 H^{3/2}}
 \ll_A \mathcal L^{-A}. \tag{5}
\]
Here is a check of the uniformity and normalization in that lemma.
On the cyclic group of order $8H$, use the functions
\[
 \begin{aligned}
 a_z(i)&=\mathbf1_{-4H\le i<-3H}\lambda(z+i),\\
 \Delta_z(l)&=\mathbf1_{2H\le l<7H}\mathbf1_{M\mid z+l}
   \sum_{e\in\mathcal E}(\mathbf1_{e\mid z+l}-1/e),
 \end{aligned}
\]
with $\lambda(p)=\log p$ on primes and zero elsewhere. Use the
displayed integer representatives on the supports, zero elsewhere.
For $j'=n-z$ in $[0,H)$ and $i$ in the first support,
$2j'-1-i\in[2H,7H)$ and $w=z+(2j'-1-i)$ for $p=z+i$. Thus
\[
 (a_z*\Delta_z)(2j'-1)=(H\rho/\Phi)(F_R(n)-f_R(n))
\]
for unnormalized convolution, at distinct output positions.

For a fixed frequency in the unnormalized Fourier transform, fix
$z/H\bmod M$. The $M$-indicator is then fixed. Each prime $e$
contributes a periodic function of the successive block index in
this class, of period $e$ and mean zero since $(HM,e)=1$. Its
absolute value is at most two since $5H<e$. In the fourth power of
the modulus a tuple with any singleton prime has mean zero over a
full period by the Chinese remainder theorem. There are $O(Y^2)$
other tuples. Each period is at most $(2Y)^4$, each class has
$\gg N/(HM)$ blocks, and there are $O(Y^4)$ tuples. The incomplete
period error in the average is $O(Y^8 HM/N)=o(1)$. Thus the fourth
moment per frequency is $O(Y^2)$, so the mean over blocks of
$\max_\xi|\widehat\Delta_z(\xi)|^2$ is $O(Y\sqrt H)$ by summing
fourth powers before taking the square root. Parseval bounds the
sum of squared convolution outputs on a block by
$O(H\mathcal L^2\max_\xi|\widehat\Delta_z(\xi)|^2)$. Summing over
$O(N/H)$ blocks and restoring the normalization gives (5).

If $F_R(n)=0$ and $f_R(n)\ge1/2$, its summand in (5) is at least
$1/4$. Hence under (SI), for every fixed $A>0$, uniformly in $R$,
\[
 \#\{N/2\le n\le2N:F_R(n)=0\}\ll_A N\mathcal L^{-A}. \tag{6}
\]

\section{The matrix for a successful cofactor}

This step needs no prime distribution hypothesis. We use
Young \cite[Theorem~2.1, Lemma~3.1(i) and Section~8]{Y}.
The width rules are those of \cite[Lemma~2.1]{D}.
Write $R(t,b)$ for a square matrix $W$ of order $tb$ with entries
in $\{0,\pm1\}$, $WW^{\mathsf T}=tI$, and
$t$ column labels, each seen once on the support of every row.
Such a matrix has weight $t$ and width $b$.
Each label has $b$ columns since $W^{\mathsf T}W=tI$. Widths
$b$ add by direct sum at fixed $t$. Multiplying the columns of each
label by a Hadamard matrix of order $b$ fills every entry by a sign
and multiplies the Gram matrix by $b$, giving $H(tb)$.

Suppose $X\le m<2X$ is odd, $r\mid m$ is prime in $(R,2R]$ and
$n=m/r$. Then $N/2\le n\le2N$ and $n$ is odd. If $F_R(n)>0$ take
the primes just obtained. Put
\[
 L=De,\qquad Q=w/L,\qquad u=w-n=n-1-p,\qquad v=L-u.
\]
Then $g\mid Q$, $u$ is odd, $3H\le u\le5H-2$, $w=n+u\le4X$ and
$p=w-2u-1$. Indeed $p$ is odd since $I_z$ lies above two, and
$z\le n\le z+H-1$ while $z-4H\le p\le z-3H-1$. As $L/u\ge D\mathcal L^4/5$, we have
$L\ge100(u+1)$ and $L\ge u\log^3 u$ for large $X$. Both $u$ and
$v$ exceed $8gG^2$. Young \cite[Theorem~2.1]{Y} gives $R(2n,4d')$ with
$d'$ odd and
\[
 d'\ll B^2 L^{14}\ll B^2(2D)^{14} R^{14/100}\le R^{1/3}
\]
for large $X$ (absorbing constants). Young \cite[Section~2]{Y} also gives
$R(2n,b_0)$ for $b_0=B/2$, dyadic and divisible by four. This follows
by evaluating a length $n$ packet at the cyclic shift of order $n$.
The packet identity gives weight $2n$ and each row sees both column
colors once per cyclic position, giving $2n$ labels at order $nB$.
Since $d'b_0<r$, choose $0\le i<b_0/4$ solving
$d'i\equiv r\bmod (b_0/4)$. Then $4r=4d'i+b_0 k$ with $k\ge0$.
Thus we have $R(2n,4r)$.

To fill it we need just $H(4r)$. For $r\equiv1\bmod M$ we have
$g\mid r-1$ and $r-1\le4X$. Young \cite[Lemma~3.1(i)]{Y} gives a skew
conference matrix of order $r-1$, so adding the identity gives
$H(r-1)$. The implication (8) proved below with $s=1$ gives $H(4r)$.
Filling now gives $H(8rn)=H(8m)$. In particular the congruence
on $r$ was used only to supply $H(4r)$.

\section{Divisor moments under (SI)}

Fix $j\ge1$, write $a_0=2^j$, and take the primes
$P=a_0m+1$ with $X\le m<2X$ odd. Let $\mathcal P_R$ consist of
the primes in $(R,2R]$ congruent to $1\bmod M$, and let
$\mathcal P$ be their union. Set
\[
 \mu=\sum_{r\in\mathcal P}\frac1r,\qquad
 S=\sum_{r\in\mathcal P}\frac1{r-1},\qquad
 W(m)=\sum_{r\in\mathcal P}\mathbf1_{r\mid m}.
\]
The Siegel and Walfisz estimate \cite[Theorem~3.4]{F} and
partial summation as in Young \cite[Section~11]{Y} give
\[
 S=\mu+o(1),\qquad
 \mu=\frac{(1/10)\log\log X+O(1)}{\Phi}
     =(\log\log X)^{1-o(1)}. \tag{7}
\]
Indeed the full blocks form one interval with endpoints within a factor
two of $\exp(\mathcal L^{9/10})$ and $X^{1/10}$. The main integral is
$\Phi^{-1}\int dt/(t\log t)$ between those endpoints. At every $t$
here $M\le\log t$ for large $X$, so a weighted error $O(t/\log^3 t)$
gives $o(1/\Phi)$ after partial summation. Also
$\sum_{r\in\mathcal P}1/(r(r-1))=o(1)$ by the lower cutoff.

\subsection{The first two moments}

Use the Bombieri and Vinogradov theorem as stated in \cite[Theorem~4.2]{F}, following \cite[Section~4.1]{F}. Let
\[
 T_j=\frac{\operatorname{Li}(2a_0X+1)-\operatorname{Li}(a_0X+1)}
                {\varphi(2a_0)}\sim X/\log X .
\]
For $d=1$, a single $r$, or a product of two distinct primes of
$\mathcal P$, the condition $d\mid m$ selects one class modulo $2a_0d$,
given by
\[
 P\equiv a_0+1\bmod 2a_0,\qquad P\equiv1\bmod d .
\]
It is reduced and $\varphi(2a_0d)=\varphi(2a_0)\varphi(d)$.
Write the count as $T_j/\varphi(d)+E_d$. Distinct unordered products
give distinct moduli by unique factorization. All are at most
$2a_0X^{1/5}$, below the level in \cite[Theorem~4.2]{F} at both endpoints
for fixed $j$ and large $X$. Thus
$\sum_d|E_d|\ll_j X/\mathcal L^5$. Switching endpoint conventions
costs at most $O(1)$ per modulus, hence $O(X^{1/5})$ overall.

Write $\Pi$ for the number of primes in the sample. With sums over
that sample, expansion of $W$ and $W^2$ gives
\[
 \begin{aligned}
 \Pi&=T_j+O_j(X/\mathcal L^5),\\
 \sum_P W(m)&=T_j S+O_j(X/\mathcal L^5),\\
 \sum_P W(m)^2&=T_j\left(S+S^2-\sum_{r\in\mathcal P}(r-1)^{-2}\right)
                      +O_j(X/\mathcal L^5).
 \end{aligned}
\]
The diagonal contributes $S$, and each unordered off-diagonal pair
occurs twice. Division by $\Pi$ gives mean $S+O_j((1+S)/\mathcal L^4)$.
The variance is at most $S+O_j((1+S)^2/\mathcal L^4)=S+o(1)$,
hence at most the mean plus $o(1)$. By (7) and Chebyshev's inequality only
$O_j(\Pi/S)$ primes have $W(m)<S/2$.

\subsection{Exceptional pairs}

Under (SI), (6) bounds the number of pairs $(m,r)$ with $r\mid m$,
$r\in\mathcal P_R$ and $F_R(m/r)=0$, summed over all scales, by
\[
 \ll_A \mathcal L^{-A}\sum_R|\mathcal P_R|X/R
 \le 2X\mathcal L^{-A}\mu
\]
up to the implied constant. This counts even the pairs for which
$a_0m+1$ is composite. At $A=4$ it is $o(\Pi)$.
If $W(m)\ge S/2$ but $H(8m)$ fails, at least $S/2$ such pairs belong
to $m$. Together with the small values of $W$ this gives
$O_j(\Pi/S)=o_j(X/\log X)$ exceptions in the block.

To pass to $P\le x$ discard $m\le\sqrt x$ and use dyadic blocks
up to $x/a_0$, enlarging the top block if needed. The relative error
tends uniformly to zero on the remaining blocks for fixed $j$, and
their lengths sum to $O_j(x)$. Thus (SI) gives $H(8m)$ outside $o_j(x/\log x)$ exceptions
for each fixed $j$.

\section{Returning to the prime}\label{return}

The following matrix implication is independent of (SI). For an
odd prime $P$ and dyadic $s$, Farrell \cite[Lemma~4.3]{F} gives
\[
 H(s(P-1))\ \Longrightarrow\ H(4s^2P). \tag{8}
\]
Here is a check, including the multiplicities. Take disjoint sets
$A,B'$ of size $a=P-1$, and two further points $e,f$. Each point
has $s$ labels indexed by $V=\mathbb F_2^{\log_2 s}$. Write $W_s$
for the Walsh matrix. On each of $A\cup\{e,f\}$ and $B'\cup\{e,f\}$
take $s$ copies of a conference matrix of order $P+1$ tensored with
$W_s$, labelling by point and inner index. Each row omits one whole
point on its side and each omission occurs $s^2$ times. For the
conference input (Young \cite[Section~3]{D}), border the matrix
$(\chi(x-y))_{x,y\in\mathbb F_P}$ of quadratic characters by ones,
with zero corner. Its core row sums vanish, and distinct core rows
have dot product $-1$ since $(x-y)/(x'-y)$ runs over the field
except $1$ as $y\ne x'$ varies. Thus the bordered Gram is $PI$.

For a Hadamard matrix $J$ of order $sa$ put
\[
 U=J\otimes I_s,\qquad V_0=I_{sa}\otimes W_s,\qquad
 Z=\begin{pmatrix}U&V_0\\V_0^T&-U^T\end{pmatrix}.
\]
The diagonal Grams add to $(sa+s)I=sPI$, and $UV_0-V_0U=0$.
Index the columns in each half by $(z,h,i)$ with point $z$ of
that side and $h,i\in V$, and label by $(z,h+i)$. Each top row
sees all of $A$ and one point of $B'$ because $U$ varies $h$ at
fixed $i$ at every point and $V_0$ varies $i$ at fixed $h$ at one
point. Each bottom row has the reversed description. Each pattern
occurs $s^2$ times.

In the direct sum pair each ordinary omission with the row seeing
the opposite ordinary side and that point. Pair omissions of $e$
with omissions of $f$ across sides in both directions. There are
$2sP$ labels and order $2s^2(P+1)+2s^2a=4s^2P$. The rows in each
pair have disjoint supports and complementary labels. Sums and
differences double the weight, giving $R(2sP,2s)$, filled by
$W_{2s}$. This proves (8), including the case $s=1$ of \cite[Lemma~3.3]{D}.

Under (SI) take $s=2^{\max(0,3-j)}$. Then $s(P-1)=2^{\max(3,j)}m$,
so tensoring with a Walsh matrix as needed supplies the premise
of (8) from $H(8m)$. The resulting multipliers of $P$ are $64,16,4$ for $j=1$, $j=2$ and
$j\ge3$, respectively. Doubling reaches each asserted common
multiplier. For fixed $J$ the classes $1\le j<J$ together cost
$o_J(x/\log x)$ exceptions. The tail $j\ge J$ has limiting fraction
$1/\varphi(2^J)$ among all primes by the prime number theorem in
progressions (\cite[Theorem~3.4]{F}). Let $J$ tend to
infinity. The classes $1\bmod4$ and $1\bmod8$ each have positive
relative density, so the same tail argument applies within them.
In fact the same tail argument pools the failures of the two
assertions for $m$ and $P$ into one exceptional set of size
$o(x/\log x)$. This proves Theorem~\ref{main} under (SI), and
Proposition~\ref{si} supplies (SI) under (G).

\section{Counting the primes missed by the test}\label{quant}

We can now use the prime conclusion to supply more of the matrices
$H(4r)$ used for filling. Counting odd parts with no such divisor
gives a stronger bound than the variance argument. It also gives a
lower bound on the number missed by this particular test.

Here is the precise rule. Assign each odd prime $P$ to the
dyadic block $X\le m<2X$ containing the odd part of $P-1$.
The original test in Sections~\ref{test} to~\ref{return} succeeds
if some $r\mid m$ in $\mathcal P_R$ has $F_R(m/r)>0$.
Fix a sufficiently large integer $b$. In both tests declare every
block with $X<b$ to be a miss. Call a prime
$r\equiv1\pmod8$ eligible if this original test succeeds with
$r$ as target. Thus (8) supplies $H(4r)$ for each eligible $r$.
For either cutoff below retain dyadic $R$ up to $2R\le X^{1/10}$.
The new test succeeds if for some such $R$ there is an eligible
$r\in(R,2R]$ dividing $m$ with $F_R(m/r)>0$.
Only the original test is used to decide eligibility.

\begin{theorem}\label{misses}
For every sufficiently large fixed $b$, under the respective inputs
the number of odd primes $P\le x$
missed by the new test has the following orders of magnitude.
\[
 \begin{array}{c|c|c}
 \text{input}&\text{lower cutoff for }R&
       \text{number missed}\\ \hline
 \text{(SI)}&\exp(\mathcal L^{9/10})&
       \asymp (x/\log x)(\log x)^{-1/40}\\
 \text{(G)}&\mathcal L^{4000}&
       \asymp (x/\log x)(\log\log x/\log x)^{1/4}
 \end{array} \tag{9}
\]
The same bounds hold for each fixed $j\ge1$. The constants may
depend on $b$ and, for the fixed valuation bounds, on $j$. The
upper bounds also hold for the number of odd primes failing any
applicable conclusion of Theorem~\ref{main}. We assert no lower
bound for failures of matrix existence.
\end{theorem}

\subsection{The extra scales under (G)}

Under (G) keep $2R\le X^{1/10}$ but allow $R\ge\mathcal L^{4000}$.
We still have $N\ge X^{9/10}$ and $Y\le X^{1/1000}$, now with
$Y\ge\mathcal L^{40}$ and $H\gg\mathcal L^{36}$. The matrix
inequalities above continue to hold since $B,D,g,G$ are all
$\mathcal L^{o(1)}$. Equation (1) applies, the endpoint error is
still $o(H/\Phi)$, and the first bound in (4) divided by $N$ is
$O(\mathcal L^{-23})$ using $C=6$ and $\Phi\le\mathcal L$.
In the proof of (5), $5H<Y$, $Y^8HM/N=o(1)$, and the first bound
there is
\[
 \ll \mathcal L^{12}/\sqrt Y\le\mathcal L^{-8}
\]
using $\rho^{-1}\ll\log Y\ll\mathcal L$ and $\Phi\le\mathcal L$.
Thus on either grid in (9), under its indicated input, the number
of bad pairs for any subset of the primes in the grid is
$O(X\mathcal L^{-3})$ by the summation after (7), using only
$\sum_{r\le X}1/r\le 1+\log X$ over all positive integers.
This bound is uniform in $j$.

\subsection{Counting missing divisors}

The next count uses just the prime estimates in
\cite[Theorems~3.4 and~4.2]{F}. Let $\mathcal T$ be any subset of the primes
$r\equiv1\bmod8$ in either grid. For $a_0=2^j\le\mathcal L^3$ in
the sample above, put $S_{\mathcal T}=\sum_{r\in\mathcal T}1/(r-1)$.
Uniformly,
\[
 \#\{P=a_0m+1\ {\rm prime}: X\le m<2X,\ m\ {\rm odd},
          \ r\nmid m\ \text{for all }r\in\mathcal T\}
 \asymp \frac{X}{\mathcal L}\exp(-S_{\mathcal T}). \tag{10}
\]

To prove this, split $\mathcal T$ into bands indexed by $i\ge0$ with
\[
 X^{1/(10\cdot4^{i+1})}<r\le X^{1/(10\cdot4^i)}.
\]
Use only nonempty bands. For $p_r=1/(r-1)$ each band has mass
$\lambda_i=\sum_{r\ {\rm in\ band}\ i}p_r\le(\log4)/4+o(1)<0.4$.
This follows by partial summation in the class $1\bmod8$. Even the
lower endpoint of the last nonempty band tends to infinity, since it
is at least the fourth root of the grid cutoff.

Let $W_i$ count the divisors from band $i$, $I_i=\mathbf1_{W_i=0}$,
and set
\[
 k_i=2(i+1),\qquad
 U_i=\sum_{l=0}^{k_i}(-1)^l\binom{W_i}{l},\qquad
 D_i=\binom{W_i}{k_i+1}.
\]
The alternating binomial identity gives $0\le U_i-I_i\le D_i$.
Telescoping the difference of products gives
\[
 \prod_i U_i-\sum_i D_i\prod_{b\ne i}U_b
 \ \le\ \prod_i I_i\ \le\ \prod_i U_i. \tag{11}
\]
Both bounds expand in divisibility indicators $\mathbf1_{d\mid m}$
for squarefree $d$ with coefficients of modulus at most one. Each
subset is specified by its primes in each band, and in a correction
term just one band exceeds its cutoff. All such products satisfy
\[
 \frac{\log d}{\log X}
 \le\frac1{10}\left(1+\sum_{i\ge0}\frac{2(i+1)}{4^i}\right)
 =\frac{41}{90}<\frac12 .
\]
Thus $2a_0d$ is still in the range of the Bombieri and Vinogradov theorem at both
endpoints. As in the moment calculation, each different $d$ gives
a different modulus. With exponent nine in \cite[Theorem~4.2]{F} the total
counting error in either bound is $O(X\mathcal L^{-6})$, including
$O(X^{41/90})$ for endpoints. Here $a_0\le\mathcal L^3$ and
$T_j\sim X/\mathcal L$ uniformly.

The main terms equal $T_j$ times the expectations of the bounds in
(11) for independent Bernoulli variables, one per prime with probability
$p_r$, since their joint moments are $1/\varphi(d)$. In this model
\[
 E I_i=\prod_{r\ {\rm in\ band}\ i}(1-p_r)\ge1-\lambda_i\ge0.6,
 \qquad E D_i\le\lambda_i^{k_i+1}/(k_i+1)!.
\]
The sum of $E D_i/E I_i$ is at most
$\sum_{i\ge0}0.4^{2i+3}/(0.6(2i+3)!)<0.02$ since the first term
is less than $0.018$ and the successive ratios are at most $0.008$.
Consequently $\prod E U_i$ is between $\prod E I_i$ and
$e^{0.02}\prod E I_i$. The subtracted terms in expectation total
at most $0.02\prod E U_i$ by independence. Both bounds are therefore
comparable to
$\prod_{r\in\mathcal T}(1-p_r)=\exp(-S_{\mathcal T}+o(1))$,
since $\sum p_r^2=o(1)$. Also
$S_{\mathcal T}\le(\log\log X)/4+O(1)$ by the same prime estimate,
so the counting error is negligible. This proves (10).

On either grid under its indicated input, suppose every $r\in\mathcal T$
comes with $H(4r)$. Use only these $r$ and require $F_R(m/r)>0$ for
one divisor on the grid. The number missed is at least (10). Any
additional miss supplies a bad pair, and the pair bound above is
$o((X/\mathcal L)e^{-S_{\mathcal T}})$. Thus (10) also gives the
order of magnitude of misses. In particular, with the original
$r\equiv1\bmod M$ under (SI), the fraction missed is comparable to
$e^{-S}$ with $S$ from (7).

\subsection{Reusing the prime conclusion}

First assume (SI) and keep the original test $r\equiv1\bmod M$.
For sufficiently large $X$, (7) gives $S\ge2\sqrt{\log\log X}$.
Thus the preceding estimate gives
\[
 \ll (X/\mathcal L)\exp(-2\sqrt{\log\log X})
\]
misses in the block, uniformly in $2^j\le\mathcal L^3$.

Here and for (9), sum a block bound up to $x$ by first discarding
$2^j>(\log x)^2$. Such $P$ are all one modulo the least power of
two exceeding $(\log x)^2$, costing $O(x/\log^2 x)$ even among
integers. Among the remaining $j$ discard $m\le\sqrt x$ at cost
$O(\sqrt x\log\log x)$. On all blocks left, $\log X\asymp\log x$
and $2^j\le\mathcal L^3$ for large $x$. Their lengths sum to $O(x)$
by the geometric sum over $j$. For lower bounds in (9), one full
block with $X\asymp x/2^j$ for fixed $j$ suffices.

It follows under (SI) that the original test misses at most
$O((x/\log x)\exp(-\sqrt{\log\log x}))$ primes up to $x$.
Their reciprocal sum converges by partial summation, since
$\int_1^\infty e^{-\sqrt u}\,du<\infty$ with $u=\log\log x$.

Now take $\mathcal T$ to be the eligible primes on the chosen grid.

On either grid under its indicated input, the omitted primes in this
class have mass $o(1)$ as the lower cutoff tends to infinity by the
convergence just proved. Thus, writing $R_{\min}$ for the cutoff,
\[
 S_{\mathcal T}=\frac14(\log\log X-\log\log R_{\min})+O(1)
\]
by partial summation in the class $1\bmod8$, including dyadic
rounding. For the original grid under (SI) this gives
$e^{-S_{\mathcal T}}\asymp\mathcal L^{-1/40}$. For the extended
grid under (G) it gives
$e^{-S_{\mathcal T}}\asymp(\log\mathcal L/\mathcal L)^{1/4}$.
Applying (10) to the misses and summing as above proves (9).

\section{Uniformity for growing valuations}\label{grow}

\begin{corollary}\label{uniform}
Assume (G). Among primes $P\le x$ with $\nu_2(P-1)=j$, the
fraction missed by the extended test of (9) is
$O((\log\log x/\log x)^{1/4})$, uniformly for
\[
 1\le j,\qquad 2^j\le c_0\sqrt x/\log x
\]
for some $c_0>0$. These samples are nonempty for all sufficiently
large $x$. The same upper bound holds for the fraction failing any
applicable conclusion of Theorem~\ref{main}.
\end{corollary}

The proof avoids summing progression errors
for products involving a large $2^j$.

First take arbitrary $a_0=2^j$, $j\ge1$, in the block $[X,2X)$.
For primes $a_0m+1$ with no divisor of $m$ in $\mathcal T$, the
possible $m$ avoid one residue modulo every odd prime $p\le X^{1/10}$,
namely $-a_0^{-1}$. They avoid the additional distinct residue zero
if $p\in\mathcal T$. Call the number of these exclusions $\omega(p)$,
using zero elsewhere. Apply the arithmetic large sieve of \cite[Theorem~2.5]{F} to $m$ with $Q=X^{1/3}$. Its numerator is
$O(X)$ and its denominator is
\[
 \sum_{d\le Q,\ d\ {\rm squarefree}}
      \prod_{p\mid d}\frac{\omega(p)}{p-\omega(p)} .
\]
Without the cutoff this is $\prod_p(1-\omega(p)/p)^{-1}$. Normalize
the summands by the full product. Each prime then occurs with
probability $\omega(p)/p$, so the mean of $\log d$ is at most
$2\sum_{p\le X^{1/10}}(\log p)/p=(1/5)\log X+O(1)$ by \cite[Theorem~3.4]{F}. Markov's inequality leaves a fixed positive fraction
of the product below $Q$. The same theorem gives
\[
 \prod_p(1-\omega(p)/p)
 \ll \mathcal L^{-1}\prod_{r\in\mathcal T}(1-1/(r-1))
 \le \mathcal L^{-1}e^{-S_{\mathcal T}}.
\]
Adding the bad pairs gives the upper bound in (10) for test misses
under the indicated input, now uniformly in $j$ without a cutoff.

It remains to lower bound the sample size. We give the smoothed
estimate used for this, to specify the logarithm in the range of $j$.

\subsection{A smoothed count under (G)}

Fix a nonnegative smooth $w$ supported in $(1/2,1)$ with integral one.
Under (G), for dyadic $q\le x$ and $(a,q)=1$, we have
\[
 \sum_{p\equiv a\bmod q}(\log p) w(p/x)
 =x/\varphi(q)+O_w(\sqrt x\log x), \tag{12}
\]
where the sum is over primes. Use the notation of (2) with $N=x$.
The Mellin transform $W(s)=\int_0^\infty w(y)y^{s-1}\,dy$ and its
first two derivatives are $O_w((1+|t|)^{-2})$ on
$1/2\le\Re s\le2$, by integration by parts in $\log y$. Mellin
inversion (Fourier inversion in $\log y$) and the shift used in (3)
give
\[
 \sum_n\Lambda(n)\chi(n)w(n/x)=bx+
 \frac{x^\sigma}{2\pi}\int_{\mathbb R}
          A(\sigma+it)W(\sigma+it)x^{it}\,dt .
\]
Equation (2) justifies the shift. For the sharper bound on the integral
we keep the poles of the logarithmic derivative individually.

For any integer $k$, on $|t-k|\le1$ one has
\[
 A(\sigma+it)=-\sum_{\rho}\frac1{\sigma+it-\rho}
                    +O(\log(q(3+|k|))), \tag{13}
\]
where the sum lists the zeros of $F$ within distance $1.90$ of
$2+ik$, with multiplicity, and there are $O(\log(q(3+|k|)))$ such
zeros. Here is a proof. In coordinates $z=s-2-ik$, $F$ is bounded
by $O(q(3+|k|))$ on $|z|\le r_0=1.95$ by the partial summation
formula above. Its center value has modulus bounded below by a
positive constant by the Euler product. Divide out each listed zero
$\alpha=\rho-2-ik$ by the factor
\[
 \frac{r_0(z-\alpha)}{r_0^2-\bar\alpha z}.
\]
This factor has modulus one on the boundary, and at most $1.90/r_0$
at the center. The quotient is holomorphic, so its upper bound is
unchanged by the maximum principle. The increase at the center proves
the asserted zero count. It also leaves a lower bound at the center.
The quotient is zero-free on $|z|<1.90$, so the disk argument of
(2) with fixed radii gives a logarithmic derivative
$O(\log(q(3+|k|)))$ on $|z|\le1.81$. This contains the needed
segment since $\sqrt{1.5^2+1}<1.81$. Each removed factor has
logarithmic derivative $1/(z-\alpha)+O(1)$ there. Restoring the
principal rational factor costs $O(1)$. This proves (13).

For each $k\in\mathbb Z$ integrate on $[k,k+1]$. Put
$L_0=\log x$, $f(t)=W(\sigma+it)$ and
$B_k=\sup_{[k,k+1]}(|f|+|f'|)\ll_w(1+|k|)^{-2}$.
For a zero $\rho=\beta+i\gamma$ in (13) let
$d=\sigma-\beta\ge1/L_0$ by (G). Integrating once by parts against
$e^{itL_0}$ gives
\[
 \left|\int_k^{k+1}\frac{e^{itL_0}f(t)}{d+i(t-\gamma)}\,dt\right|
 \le \frac{B_k}{L_0}
 \left(\frac3d+\int_{\mathbb R}\frac{dt}{d^2+(t-\gamma)^2}\right)
 \le (3+\pi)B_k .
\]
The two boundary terms and the derivative of $f$ account for $3/d$.
Counting zeros and including the remainder in (13), the full
integral costs
$O_w(\sum_k\log(q(3+|k|))/(1+|k|)^2)=O_w(\log x)$.
Since $x^\sigma=e\sqrt x$, averaging over characters now gives (12)
with prime powers included. Squares cost $O(\sqrt x\log x)$ and
higher powers $O(x^{1/3}\log^2 x)$, proving (12).

With $q=2a_0$, $a=a_0+1$, take $c_0$ small enough that the error
in (12) is at most half of $x/a_0$ for $a_0\le c_0\sqrt x/\log x$.
As $w$ is bounded, this gives $\gg x/(a_0\log x)$ primes in the
sample. Put $Z=x/a_0$ and discard $m\le\sqrt Z$. On the remaining
dyadic blocks $\log X\asymp\log x$ since $Z\ge\sqrt x$. Summing
the uniform upper bound for the extended test costs
$O((Z/\log x)(\log\log x/\log x)^{1/4})$, also absorbing $\sqrt Z$.
Division gives the fraction in Corollary~\ref{uniform} under (G).
Each test success supplies the applicable orders, which proves
the last assertion.

\section{A hypothesis on nonempty intervals}\label{alternate}

One prime in almost every short interval supplies many primes in a
longer block. We give a qualitative criterion which uses this
observation in place of a main term for the short interval.

\begin{itemize}
\item[(NE)] For some fixed $0<\alpha<1/14$, on the original grid
  there are real lengths $1\le h=h(X,R)\le R^\alpha$ such that,
  uniformly in $R$ as the integer $X$ tends to infinity,
  \[
   \sum_{a\bmod M,\ (a,M)=1}
    \operatorname{meas}\{x\in[N/3,3N]:
                        \theta((x,x+h];M,a)=0\}=o(N\Phi).
  \]
\end{itemize}
Equivalently one can require that for each $\epsilon>0$, at every
sufficiently large $X$ and each such $R$ there is an admissible $h$
giving a sum at most $\epsilon N\Phi$. Indeed one can take
$h=R^\alpha$ by monotonicity. With $\alpha=1/100$, (SI) suffices by
taking $h=H$, dividing by $(H/\Phi)^2$ and summing over classes.

\begin{proposition}\label{ne}
Under (NE) the conclusions of Theorem~\ref{main} hold without
using (SI) or (G).
\end{proposition}

\subsection{One scale for each cofactor interval}

Assume (NE). Fix $\max(\alpha,1/100)<\beta<1/14$ and an integer
$k\ge2$ with $\alpha<\beta(1-1/k)$. For every large integer $N$ put
$V=(\log N)^{9/10}$. Choose a dyadic $R$ in
$[\exp(3V/2),2\exp(3V/2)]$ and set $X=NR$.
Then $\log X=\log N+O(V)$, so $R\ge\exp((\log X)^{9/10})$ and
$2R\le X^{1/10}$. This is why (NE) uses all large integer $X$.
In this subsection and the next, $M,\Phi,\mathcal L$ refer to this $X$.
Put
\[
 Y'=R^\beta,\qquad H'=\lfloor Y'/\mathcal L^4\rfloor .
\]
Use primes $Y'<e\le2Y'$ and denote their reciprocal sum by $\rho'$.
The proof of the second width works with $Y',H'$ for every odd
$n\in[N,2N]$ passing this cofactor test. Indeed $L/u\ge D\mathcal L^4/5$
and $d'b_0\ll B^3(2D)^{14}R^{14\beta}=o(R)$. In particular
$d'\le R\le25\exp(2V)$. The prime used to fill this width will be
chosen separately.

\subsection{The number of bad cofactors}

Write $z=H'\lfloor n/H'\rfloor$, $t=z-4H'-1$ and
$\Theta_{z,a}=\theta((t,t+H'];M,a)$. For a block meeting $[N,2N]$
consider starts $x\in[t,t+H'-h)$. Each prime in the class contributes
to windows on a set of measure at most $h$. If
$\Theta_{z,a}<H'/(8h)$, there are at most $H'/(4h)$ such primes,
since $\log 2>1/2$. We have $h=o(H')$, so at least $H'/2$ of these
starts have empty windows. At fixed $a$ the ranges of starts are
disjoint and lie inside $[N/3,3N]$. Thus (NE) leaves $o(N\Phi/H')$
deficient pairs of a block and a class. Each has at most $H'/\Phi+1$
relevant integers $n$, since $2n-1\equiv a\pmod M$ specifies one
class modulo $\Phi=M/2$. This loses only $o(N)$ integers.

Use the kernel of (5) with the new parameters and put
$D_z=\max_\xi|\widehat{\Delta'_z}(\xi)|$. Repeating the proof of (5)
at moment $2k$ gives
\[
 \mathbb E_z|\widehat{\Delta'_z}(\xi)|^{2k}\ll_k(Y')^k,
 \qquad \mathbb E_z D_z^2\ll_k Y'(H')^{1/k}.
\]
Indeed the tuples with no singleton use at most $k$ distinct primes.
There are $O_k((Y')^{2k})$ tuples in all, each of period at most
$(2Y')^{2k}$ and bounded contribution. The error from incomplete
periods is $O_k((Y')^{4k}H'M/N)=o(1)$ since $R=N^{o(1)}$.
Sum over $8H'$ frequencies before taking the $k$-th root.

Restrict $a_z$ from (5) to primes in class $a$. Its squared norm is
$O(\mathcal L\Theta_{z,a})$. For $n$ in this block with
$2n-1\equiv a\bmod M$ and no successful pair of primes, the
convolution with $\Delta'_z$ equals $-\rho'\Theta_{z,a}$. Its
output positions are distinct. Parseval bounds the number of such
failures on a nondeficient pair by
\[
 \ll \frac{\mathcal L D_z^2}{(\rho')^2\Theta_{z,a}}
 \ll \mathcal L^3 D_z^2 h/H' ,
\]
since $1/\rho'\ll\log Y'$ by \cite[Theorem~3.4]{F}. After summing
and dividing by $N$ we get
\[
 \ll_k\Phi\mathcal L^3 hY'(H')^{1/k-2}
 \ll_k\mathcal L^{12} R^{\alpha-\beta(1-1/k)}=o(1).
\]
We used $H'\asymp Y'/\mathcal L^4$ and $\Phi\le\mathcal L$.
Consequently all but $o(N)$ odd $n\in[N,2N]$ admit
\[
 R(2n,4d'),\qquad d'\text{ odd},\qquad
 d'\le25\exp(2(\log N)^{9/10}). \tag{14}
\]

\subsection{Filling the widths in (14)}

Return to a dyadic target block $X\le m<2X$ with $a_0=2^j$ fixed.
Choose the packets and $M$ for this $X$. Take the original set of
filling primes from (7) but raise the lower endpoint for $R$ to
$\exp(3\mathcal L^{9/10})$. This changes the main integral by
$O(1)/\Phi$, so (7) and the two moment calculation still hold.
For each retained scale let $N=X/R$. Apply (14) at $N/2$ and $N$.
Outside a set $E_R$ of $o(N)$ odd cofactors in $[N/2,2N]$ we have
$d'b_0\le25\exp(2\mathcal L^{9/10})b_0<R$. The bound is uniform
since $N\ge X^{9/10}$. The width combination and filling with
$H(4r)$ therefore give $H(8m)$ for every such factorization outside
$E_R$. The parameters used in proving (14) need not equal those
of this last filling step.

The error $o(N)$ need not save a logarithm, so now count the exceptional
pairs with primality imposed, as in \cite[Section~4.2]{F}. Let $b_R(n)$
count $r\in\mathcal P_R$ with $a_0rn+1$ prime. We claim
\[
 \sum_{N/2\le n\le2N}b_R(n)^2
 \ll_j N\left(\frac{R}{M\log R\log X}\right)^2. \tag{15}
\]
For completeness use the two sieve bounds in \cite[Theorem~2.4]{F}, due to Young \cite[Lemmas~5.1 and~5.2]{D}.
Put $G_*(d)=\prod_{\ell\mid d,\ \ell\ {\rm prime}}(1+4/\ell)$.
For $r\ne r'$ apply the first bound to $a_0rn+1,a_0r'n+1$.
Both values exceed $(2N)^{1/100}$ and the product of the slopes
times the determinant is $a_0^3rr'(r-r')$. Its $G_*$ is
$O(G_*(r-r'))$ as $a_0$ is dyadic. Thus the count is
$O_j(NG_*(r-r')/\log^2 X)$. The second bound applied to the form
$r'$ itself in the class $1\bmod M$, with shift $r$ and exponent
one, gives $\sum_{r'\ne r}G_*(r-r')\ll R/(M\log R)$. Here
$M\le R^{1/5}$, $G_*(M)=3$, $r\le2R$ and $r'>R$. Exponent zero
also bounds $|\mathcal P_R|$ by $O(R/(M\log R))$. The diagonal
costs $O(NR/(M\log R))$, negligible since $R$ exceeds every fixed
power of $\mathcal L$. This proves (15).

By Cauchy's inequality the exceptional pairs with prime target in this
block number at most
\[
 \sum_{n\in E_R} b_R(n)
 =o_j\left(\frac{X}{M\log R\log X}\right).
\]
Summing over the retained scales gives $o_j(\Pi S)$, since
$\sum_R1/\log R=O(\log\log X)$ and $\Phi=M/2$. The first two
moments still give $W(m)\ge S/2$ outside $o_j(\Pi)$ exceptions.
Each remaining miss contributes at least $S/2$ exceptional pairs,
so there are only $o_j(\Pi)$ misses. The dyadic summation, (8)
and the tail in $j$ prove Proposition~\ref{ne}.

\section{Limits of the divisor test}\label{limits}

Keep the conditions $r\equiv1\pmod8$ and $r\le X^{1/10}$.
For the standard length $H\ge1$ we must have
$R^{1/100}\ge\mathcal L^4$, hence $r>R\ge\mathcal L^{400}$.
Allow every prime in this enlarged range and impose no cofactor
condition. Even then, for every fixed $j\ge1$ the number of primes
up to $x$ in that sample with no such divisor is
\[
 \gg_j (x/\log x)(\log\log x/\log x)^{1/4}.
\]
Indeed the proof of (10) applies to this larger set since the lower
endpoint of every nonempty band is at least $\mathcal L^{100}$.
Its mass is $(\log\mathcal L-\log\log\mathcal L)/4+O(1)$
by \cite[Theorem~3.4]{F} and partial summation. One complete
dyadic block of size comparable to $x/2^j$ gives the bound.
This lower bound uses neither interval hypothesis. It concerns
divisor availability alone. Under (G) the extended test has a
matching upper bound by Theorem~\ref{misses}.

\appendix
\section{Lean verification}\label{lean}

All five numbered results are machine checked. The repository is
\leanrepo. In \code{submitted-lean/prime-orders/} the audit file is
\code{OrdersAudit.lean}. The table uses paths relative to
\code{PrimeOrders/}. The namespace for \code{Orders.lean} is
\code{Young.PrimeOrders}. For every other file in the table, prepend
\code{Primes/} to the filename and use \code{Young.PrimeOrders.Primes}.

\begin{center}
\small
\begin{tabular}{@{}l>{\raggedright\arraybackslash}p{0.73\linewidth}@{}}
\hline
Result & Lean declarations and files\\
\hline
Theorem~\ref{main} &
\code{prime_valuations}, \code{prime_orders}, \code{prime_64},
\code{prime_16}, \code{prime_4}, \code{orders_g} in \code{Orders.lean}.
\code{orders_paper_si} in \code{Quantitative.lean}.
\code{joint_g}, \code{joint_si} in \code{Theorems.lean}.\\
Proposition~\ref{si} &
\code{full_si} in \code{FullSI.lean}, \code{full_to_grid} in
\code{GridTransfer.lean} and
\code{paper_si_of_g} in \code{Quantitative.lean}.\\
Theorem~\ref{misses} &
\code{misses_si}, \code{failures_si}, \code{misses_g}, \code{failures_g}
in \code{Quantitative.lean}.\\
Corollary~\ref{uniform} &
\code{smooth_of_g}, \code{uniform_g} in \code{Quantitative.lean} and
\code{uniform_failures} in \code{Theorems.lean}.\\
Proposition~\ref{ne} &
\code{orders_ne} in \code{Alternate.lean} and
\code{joint_ne} in \code{Theorems.lean}.\\
\hline
\end{tabular}
\end{center}

\subsection{Statements and hypotheses}
The predicate \code{Young.H} uses Mathlib's \code{Matrix.IsHadamard}
over the reals. The statement \code{Joint} counts a prime only once
if either of the two assertions in Theorem~\ref{main} fails.
\code{Conclusions} bounds exceptions to $H(8m)$ by $o(x/\log x)$,
counting $2$ as an exception, and gives the three relative bounds
with the corresponding prime samples as denominators. The natural
cutoffs in these qualitative statements give the same conclusions
for real $x$ by taking floors. The five \code{prime} declarations in
the first row use \code{LFunction_ne_zero_of_half_lt_re} of
\cite[\texttt{src/Main.lean}]{RHLean} through the restriction to
powers of two. The conditional declarations for (G), (SI) and
(NE) take these inputs separately.

In \code{Primes/Grids.lean}, \code{PaperSI} is (SI) at the indicated
grid lengths, allowing any fixed natural exponent. This is
equivalent to allowing a real exponent by rounding it up and
increasing it to zero if negative. \code{FullSI} uses all real
$N,h$ in Proposition~\ref{si}. The paper uses Plancherel in the
logarithm of the start. The formal proof uses truncated Perron
integrals and a Gaussian mean square for integer starts. For
$T=\lfloor N\rfloor+1$, each real window has integer start
$\lfloor x\rfloor$ and integer length $\lfloor h\rfloor$ or
$\lfloor h\rfloor+1$, both at most $T$. Each start has measure at
most one. The change in the main term is at most one. Conversely at
integral length every complete unit cell of starts gives exactly
one summand. The modulus for each $X$ in (SI) and (NE) uses the common
packet choice in \code{Eight/Packets.lean} at $8X$.

In \code{Primes/Tests.lean}, \code{Misses} quantifies over all
sufficiently large initial thresholds $b$. It asserts upper and
lower bounds for the test, both overall and at each fixed positive
valuation. The upper bound for actual failures uses \code{fails},
the union of violations of the joint assertion and the applicable
common multipliers. The uniform fraction includes positivity of the
denominator. The audit also checks the passage from success to the
matrix orders, (14) under (NE), and the results \code{positive_length}
and \code{unavoidable} of \code{Primes/Limits.lean} for
Section~\ref{limits}.

\subsection{Build and audit}
Use Lean~4.38.0-rc2, Mathlib \texttt{3b556f8} and GRH
\texttt{cd18123}. Run the following in the standalone project.
\begingroup\small
\begin{verbatim}
./prepare.sh
lake build
lake env lean OrdersAudit.lean
\end{verbatim}
\endgroup
All 26 axiom lists contain exactly \code{propext},
\code{Classical.choice} and \code{Quot.sound}, including dependencies
from the imported proofs.

\section*{Provenance}

Under the author's direction, OpenAI Codex agents
(\texttt{gpt-6.3-astra}) developed the arguments, wrote the draft
and proved the results in Lean. The port includes earlier proofs
by Codex and Claude Code \cite[Lean proofs and use of AI]{F}.
Two further Codex agents independently reviewed the mathematical
argument. Two more compared the Lean statements and definitions
with the claims, first for the qualitative result and then for all
five. All used \texttt{gpt-6.3-astra}. Claude Code coordinated the
work, running \texttt{claude-opus-5-5} for most of it and
\texttt{claude-fable-5-2} for part. It checked that the Lean sources
match the snapshot and reran the audit of all 26 declarations.

\end{document}